\documentclass[10pt,a4paper]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools,bm}
\usepackage{booktabs,array,microtype,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{tikz}
\usepackage{xcolor}
\hypersetup{pdftitle={Counterexamples to the Lew\textendash Nevo\textendash Peled\textendash Raz conjecture on the monotonicity of algebraic connectivity},
pdfsubject={Rigidity expander graphs, Conjecture 8.3 on dimension monotonicity},
pdfauthor={Ao Fan and Yongchun Lu}}
\usepackage{comment}

\setlist[enumerate]{itemsep=0pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\usepackage{cleveref}
\usepackage{needspace}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathcal T}
\newcommand{\Q}{\mathcal Q}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\F}{\mathrm F}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\Large\@title\par}%
    \vskip 1em{\normalsize\begin{tabular}[t]{@{}c@{}}\@author\end{tabular}\par}%
  \end{center}}
\makeatother

\title{Counterexamples to the Lew-Nevo-Peled-Raz conjecture\\
on the monotonicity of algebraic connectivity}
\author{{\bfseries Ao Fan$^{a, c}$}, {\bfseries Yongchun Lu$^{b, c}$}\thanks{Corresponding author.
E-mail addresses: luyongchun@shu.edu.cn (Y. Lu), fanaozzu@163.com (A. Fan)}\\
{\footnotesize $^a$ School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China} \\
{\footnotesize $^b$ Department of Mathematics, Shanghai University, Shanghai, China} \\
{\footnotesize $^c$ HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Hungary}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a graph \(G\) on \(n\) vertices and an integer \(1\le d<n\),
let \(a_d(G)\) denote the \(d\)-dimensional algebraic connectivity of \(G\).
Lew, Nevo, Peled and Raz
[Combinatorica, 2025] conjectured that
\(a_d(G)\le a_{d'}(G)\) whenever \(1\le d'<d\).
For each \(d\ge5\), we construct connected regular graphs \(G\) of
arbitrarily large order \(n\) such that
\(a_d(G)-a_{d-1}(G)\ge c_d n\), where \(c_d>0\) depends only on \(d\).
We also construct counterexamples of fixed degree for which the
difference is bounded away from zero.
\end{abstract}
\vspace{-1.6em}
\begin{quotation}
\small
\setlength{\parskip}{0pt}

\end{quotation}

\section{Introduction}

The algebraic connectivity of a graph is the minimum of the sum of
squared differences across its edges over all real functions of mean
zero and norm one. The corresponding question for a framework in
Euclidean space concerns the rates of change of its edge lengths.
How small can the sum of their squares be for a unit velocity field
orthogonal to all infinitesimal translations and rotations?

Let \(G=(V,E)\) be a finite simple graph with vertex set \(V\), edge
set \(E\) and \(n=|V|\). For \(1\le j<n\), a \emph{placement} of \(G\)
in \(\R^j\) is a map \(p\colon V\to\R^j\). Write \(p_v=p(v)\).
The \emph{stiffness matrix} \(L_j(G,p)\) is the symmetric matrix with
quadratic form
\[
 \mathcal E_p(w)=
 \sum_{\substack{\{v,z\}\in E\\p_v\ne p_z}}
 \left\langle w_v-w_z,\frac{p_v-p_z}{\|p_v-p_z\|}\right\rangle^2
 \qquad (w\colon V\to\R^j).
\]
Thus an edge of length zero contributes zero. Write \(\lambda_i\) for the
\(i\)th smallest eigenvalue of a real symmetric matrix, counted with
multiplicity. In their study of rigidity in random subgraphs, Jord\'an
and Tanigawa~\cite{JT} introduced the \emph{\(j\)-dimensional algebraic
connectivity}
\[
 a_j(G)=\sup_{p\colon V\to\R^j}\lambda_{r_j+1}(L_j(G,p)),
 \qquad r_j=\binom{j+1}{2}.
\]
The index accounts for the \(r_j\) independent infinitesimal rigid
motions of a placement that affinely spans \(\R^j\). In dimension one,
every injective placement gives the ordinary graph Laplacian.
Coincident vertices can only remove edge terms in this dimension, so
\(a_1(G)\) is the usual algebraic connectivity.

For an injective placement that affinely spans \(\R^j\), this eigenvalue
is positive precisely when the framework is \emph{infinitesimally
rigid}, that is, when only rigid motions preserve all edge lengths
to first order. This gives a quantitative version of rigidity.
For example, Theorem~1.2 of Lew, Nevo, Peled and Raz~\cite{LNPR}
gives \(s\)-regular graphs of arbitrarily large order with \(a_j\)
bounded away from zero for every fixed \(j\) and \(s\ge2j+1\).

The eigenvalue comparison in Theorem~4.2 of Jord\'an and
Tanigawa~\cite{JT} implies \(a_2(G)\le a_1(G)\). Lew, Nevo, Peled
and Raz proved \(a_j(G)\le a_1(G)\) for every \(2\le j<n\) in
Theorem~1.6 of~\cite{LNPR}. For connected graphs this bound was also
obtained independently by Alvarez-Hamelin, Giribet, Mas and Presenza
(see Theorem~4 of~\cite{AGMP}). In Conjecture~8.3 of~\cite{LNPR},
Lew, Nevo, Peled and Raz asked whether
\[
                    a_j(G)\le a_i(G)\qquad(1\le i<j<n).
\]
It suffices to compare consecutive dimensions. The comparison with
\(a_1(G)\) has a special feature. One may start with a fixed eigenvector
of the graph Laplacian and choose a velocity direction adapted to the
placement, as in the proof of Theorem~4 of~\cite{AGMP}. When both
dimensions exceed one, the two stiffness matrices depend on separate
choices of placement, and the spaces of rotations also differ.

We show that the inequality can be reversed for every pair \(d-1,d\)
with \(d\ge5\). For the same graph we bound the eigenvalue from above
at every injective placement in \(\R^{d-1}\) and from below at one
specified placement in \(\R^d\).

\Needspace{11\baselineskip}
\begin{theorem}\label{thm:main}
Let \(d\ge5\) and \(m\ge(100d)^4\) be integers. Set \(k=4d\),
let \(b=6\) for \(d=5\) and \(b=0\) for \(d\ge6\), and write
\(\beta=252-2b\). There is a connected \((m-1)\)-regular simple graph
\(G\) on \(2^dm\) vertices with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \(\displaystyle \frac m k a_{d-1}(G)
       \le246-2b+\frac{4d}{d-1}\le\beta-1.\)
\item There is an explicit injective placement \(p^*\) of \(G\) in
\(\R^d\) such that
\[
  \frac m k a_d(G)\ge\frac m k\lambda_{r_d+1}(L_d(G,p^*))
    >\frac{500\beta}{501}-\frac1{512k}>\beta-\frac34.
\]
\end{enumerate}
\end{theorem}

For \(d=5\) the theorem gives
\[
     m a_4(G)\le4780<4790<m\lambda_{16}(L_5(G,p^*))\le m a_5(G)
\]
for every integer \(m\ge500^4\). In particular, \(m=10^{13}\) gives a
counterexample on \(3.2\cdot10^{14}\) vertices. Taking \(m=500^4\)
reduces the order to \(2\cdot10^{12}\).

The construction uses \(2^d\) sets of \(m\) vertices indexed by the
sign vectors in \(\R^d\). For any placement in \(\R^{d-1}\), some
nonzero linear combination of the \(d\) coordinate functions on the
cube is orthogonal to all position coordinates. We can test this
function in every velocity direction. Averaging the resulting
quotients gives an upper bound that depends only on the edge counts
between the sets (see Lemma~\ref{lem:low}).

In dimension \(d\) we prescribe a matrix on each pair of adjacent
sets. Its trace determines the edge count, while its eigenspaces
determine which velocity differences cost little energy. The matrices
are chosen so that all nonconstant modes below the desired bound are
rotations of the cube (see Lemma~\ref{lem:cube}). To realize these
matrices in a graph, we place the endpoints of matching edges in
opposite pairs. This cancels the mixed terms between translations
and rotations. The same quadratic form then controls the translations
and each column of the local rotation matrices (see
Lemma~\ref{lem:fit}). The endpoints also give enough rigidity inside
each set to control velocities that do not agree with a rigid motion.

Section~\ref{sec:prelim} records the spectral facts used below.
Section~\ref{sec:proof} proves Theorem~\ref{thm:main}.
Section~\ref{sec:larger} treats fixed degree and stability under
edge changes (see Corollaries~\ref{cor:expander} and~\ref{cor:dense}).
Section~\ref{sec:end} explains why the scalar test cannot give a
counterexample in lower dimensions.

\section{Preliminaries}\label{sec:prelim}

We use the sum of the Euclidean inner products over the vertices
as the inner product of two fields. We write \(\dist(w,\mathcal U)\)
for the distance from a field \(w\) to a subspace \(\mathcal U\) in
the induced norm. For a matrix \(A\), let
\(\|A\|_{\F}\) and \(\|A\|_{\op}\) denote its Frobenius and operator
norms, respectively. Write \(A\succeq B\) if \(A-B\) is positive
semidefinite. We use \(I\) for the identity matrix and \(e_i\) for
the \(i\)th standard basis vector in the space under consideration.

The space of \emph{infinitesimal rigid motions} of a placement \(p\)
in \(\R^j\) is
\[
 \T_p=\{(c+Ap_v)_{v\in V}\mid c\in\R^j,\ A\in\R^{j\times j},\
                                    A^{\mathsf T}=-A\}.
\]
It lies in the kernel of \(L_j(G,p)\), since \(u^{\mathsf T}Au=0\)
for every skew-symmetric \(A\) and every vector \(u\). If the positions
affinely span \(\R^j\), their differences span \(\R^j\), so the field
determines \(A\) and \(c\) uniquely. Thus \(\dim\T_p=r_j\) and
\begin{equation}\label{eq:rayleigh}
 \lambda_{r_j+1}(L_j(G,p))=
 \min_{\substack{w\perp\T_p\\w\ne0}}
       \frac{\mathcal E_p(w)}{\|w\|^2}.
\end{equation}
This holds even if the kernel is larger than \(\T_p\).
By Lemma~6.2 of~\cite{LNPR}, the supremum defining \(a_j(G)\) may be
restricted to injective placements. Among these, the affinely spanning
placements are dense, and the stiffness matrix is continuous at every
injective placement. Hence an upper bound proved for all affinely
spanning injective placements bounds \(a_j(G)\).

Write \(L(G)\) for the ordinary Laplacian of \(G\). A scalar function
\(f\) on \(V\) is \emph{centered} if \(\sum_v f_v=0\). Its Laplacian
energy is \(f^{\mathsf T}L(G)f=\sum_{\{v,z\}\in E}(f_v-f_z)^2\).

For the fixed-degree construction we use a consequence of Theorem~5.5
of Marcus, Spielman and Srivastava~\cite{MSS}. For arbitrarily large
integers \(\ell\) there is a connected cubic bipartite graph \(B\)
with \(\ell\) vertices in each part such that
\begin{equation}\label{eq:mss}
                  \lambda_2(L(B))\ge3-2\cdot2^{1/2}.
\end{equation}
Indeed, their bipartite Ramanujan graphs have all adjacency eigenvalues
other than the two simple eigenvalues \(3\) and \(-3\) in the interval
\([-2\cdot2^{1/2},2\cdot2^{1/2}]\).

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Fix \(d,m,k,b,\beta\) as in Theorem~\ref{thm:main}. Write
\([d]=\{1,\ldots,d\}\), \(X=\{-1,1\}^d\) and \(N=|X|=2^d\).
For \(x\in X\) and \(T\subseteq[d]\), let \(x^T\) be obtained from
\(x\) by reversing the signs in \(T\). We call an unordered pair
\(\{x,x^T\}\) a \emph{link} if \(|T|\in\{1,2,d\}\). Denote the set
of links by \(\mathcal L\) and assign them weights according to
\[
 w_1=(43-b)(d-1),\qquad w_2=80,\qquad w_d=2d.
\]

Take disjoint sets \(V_x\) of size \(m\) for \(x\in X\), with union
\(V\). Start with a clique on each \(V_x\). For each link
\(\{x,x^T\}\), add \(kw_{|T|}\) edges between \(V_x\) and \(V_{x^T}\).
Choose all endpoints distinct, so the edges between sets form a
matching. This requires
\begin{equation}\label{eq:degree}
 D=k\left(dw_1+\binom d2 w_2+w_d\right)
  =4d^2\big((83-b)(d-1)+2\big)<332d^3<m
\end{equation}
vertices in each set. Since \(k\) is even, we can partition the edges
of each link into pairs. For each pair, delete the edge joining its
two endpoints in \(V_x\) and the edge joining its two endpoints in
\(V_{x^T}\). Each vertex used by the matching gains one edge and loses
one. The resulting graph \(G\) is simple and \((m-1)\)-regular.
Each \(V_x\) still induces a connected graph, and the links that reverse
one sign connect the sets along the cube. Thus \(G\) is connected.
Relabeling the vertices within the sets identifies any two choices of
endpoints and pairings.

The first estimate uses only the number of edges between sets.
It is uniform over all placements in the lower dimension.

\begin{lemma}\label{lem:low}
The graph \(G\) satisfies
\(\frac m k a_{d-1}(G)\le246-2b+4d/(d-1)\).
\end{lemma}
\begin{proof}
Fix an affinely spanning injective placement \(q\colon V\to\R^{d-1}\).
There is a nonzero \(h\in\R^d\) such that, with \(f_x=h^{\mathsf T}x\),
\[
                     \sum_{x\in X} f_x\sum_{v\in V_x}q_v=0.
\]
Indeed, these are \(d-1\) homogeneous equations in \(d\) unknowns.
Since \(\sum_x x=0\) and \(\sum_x xx^{\mathsf T}=NI\), we have
\(\sum_x f_x=0\) and \(\sum_x f_x^2=N\|h\|^2>0\). For \(1\le i<d\),
let \(w^{(i)}_v=f_xe_i\) on \(V_x\). This field sums to zero, and for
every skew-symmetric \(A\) its inner product with the rotation
\(v\mapsto Aq_v\) is \(e_i^{\mathsf T}A\sum_x f_x\sum_{v\in V_x}q_v=0\).
Thus \(w^{(i)}\perp\T_q\) and \(\|w^{(i)}\|^2=m\sum_x f_x^2\).

An edge within a set contributes zero. On an edge between \(V_x\)
and \(V_y\), the sum of the squared components of the unit direction
is one, so
\begin{align*}
 \sum_{i=1}^{d-1}\mathcal E_q(w^{(i)})
 =k\sum_{\{x,x^T\}\in\mathcal L}w_{|T|}(f_x-f_{x^T})^2=2k\big(w_1+(d-1)w_2+w_d\big)\sum_x f_x^2 .
\end{align*}
For the last equality, each coordinate changes sign on one singleton,
\(d-1\) pairs and the full set of flips at each vertex. The coordinate
functions are therefore eigenfunctions of the weighted Laplacian with
the same eigenvalue \(2(w_1+(d-1)w_2+w_d)\). By \eqref{eq:rayleigh}
the least quotient is at most the average of these \(d-1\) quotients.
Dividing by the common squared norm and taking the supremum over \(q\)
gives the result.
\end{proof}

We now choose edge directions in dimension \(d\). The number of edges on a link
determines the trace of the sum of its direction projections. We choose
a matrix of trace \(w_{|T|}\) on each link and later realize \(k\)
copies of it by the matching edges.

For \(U\subseteq[d]\), let \(I_U\) be the diagonal projection onto the
coordinates in \(U\), let \(\one_U\) be the indicator vector of \(U\)
in \(\R^d\), and set \(J_U=\one_U\one_U^{\mathsf T}\).
Complements are taken in \([d]\). Define
\[
 N_T=\begin{cases}
  43I_{T^c}-bJ_{T^c},&|T|=1,\\
  40J_T,&|T|=2,\\
  2J_T,&|T|=d .
 \end{cases}
\]
For \(x\in X\), let \(D_x=\diag(x_1,\ldots,x_d)\).
On a link with \(y=x^T\), define \(M_{xy}=D_xN_TD_x\).
Since \(N_T\) is supported entirely on \(T\) or entirely on \(T^c\),
we have \(M_{xy}=M_{yx}\). Also \(\tr M_{xy}=w_{|T|}\).
For a field \(t=(t_x)_{x\in X}\) with values in \(\R^d\), define
\[
 \Q(t)=\sum_{\{x,y\}\in\mathcal L}
           (t_x-t_y)^{\mathsf T} M_{xy}(t_x-t_y).
\]
Write \(\bar t=N^{-1}\sum_x t_x\), also viewed as a constant field,
and let \(\T_X\) be the space of rigid motions of the placement
\(x\mapsto x\) of \(X\) in \(\R^d\).

The upper bound in Lemma~\ref{lem:low} is at most \(\beta-1\) after
scaling by \(m/k\). We chose the matrices so that \(\Q\) has a lower
bound of \(\beta\) on unit fields orthogonal to \(\T_X\). We also
need a bound on rotations, since a rotation of the cube need not
agree with a rigid motion at the matching endpoints.

\begin{lemma}\label{lem:cube}
For a field \(t\) on \(X\), write its orthogonal decomposition as
\(t_x=\bar t+Bx+h_x\), where \(B^{\mathsf T}=-B\) and \(h\perp\T_X\). Then
\begin{equation}\label{eq:joint}
 \Q(t)\ge\beta\|h\|^2+2(43-b)N\|B\|_{\F}^2
             \ge74\|t-\bar t\|^2.
\end{equation}
\end{lemma}
\begin{proof}
We decompose the form using the characters of \(X\). Within each
summand, only the sums of the coordinates on two complementary sets
enter the nondiagonal terms.

For \(S\subseteq[d]\) let \(\chi_S(x)=\prod_{i\in S}x_i\).
These functions form an orthogonal basis by sign symmetry. Since
multiplication by \(D_x\) at each vertex is an isometry, the spaces of
fields of the form
\[
                   t_x=\chi_S(x)D_x a,\qquad a\in\R^d,
\]
give an orthogonal decomposition. On a link with flip set \(T\),
\[
 D_x(t_x-t_{x^T})=
 \chi_S(x)\big(I-(-1)^{|S\cap T|}(I-2I_T)\big)a.
\]
For fixed \(T\), summing over \(x\) counts each link twice and cancels
the mixed terms between distinct characters. On the support of \(N_T\)
the factor after \(\chi_S(x)\) is either zero or twice the identity.
For a singleton it is nonzero precisely when the flipped coordinate
is in \(S\). For a pair the two coordinates must both lie in \(S\)
or both lie outside \(S\), and for \(T=[d]\) the size of \(S\) must
be even. Writing \(s=|S|\) and \(\delta_s=1\) for even \(s\) and \(0\) for odd
\(s\), we obtain
\[
 H_S(a)=\frac{\Q(t)}{2N}
 =\sum_{i\in S}a^{\mathsf T}N_{\{i\}}a
 +40\!\!\!\sum_{\substack{i<j\\ i,j\in S\ \mathrm{or}\ i,j\in S^c}}
       (a_i+a_j)^2
 +2\delta_s\Big(\sum_i a_i\Big)^2 .
\]
Here \(\|t\|^2=N\|a\|^2\), so our target on the complement of the
rigid motions is \(H_S(a)\ge\theta\|a\|^2\), where
\(\theta=\beta/2=126-b\).

Let \(C=S^c\), \(A_1=\sum_{i\in S}a_i\), \(A_2=\sum_{i\in C}a_i\),
and write \(a_U\) for the restriction of \(a\) to \(U\). Define
\[
 u=83s-123-b,\qquad v=40d+3s-80,\qquad q=b(s-1)-2\delta_s.
\]
Expanding the squares gives
\begin{equation}\label{eq:block}
 H_S(a)=u\|a_S\|^2+v\|a_C\|^2+
 (40+b)A_1^2+(40-b)A_2^2-q(A_1+A_2)^2.
\end{equation}
Indeed, the sum of \((a_i+a_j)^2\) over pairs in \(U\) is
\((|U|-2)\|a_U\|^2+(\sum_{i\in U}a_i)^2\). The singleton contribution
is
\[
 43\big(s\|a\|^2-\|a_S\|^2\big)
 -b\big(s(A_1+A_2)^2-2A_1(A_1+A_2)+\|a_S\|^2\big).
\]

For \(s<d\) we have \(q\le16\), since \(b\ne0\) only for \(d=5\).
Hence the last three terms of \eqref{eq:block} sum to at least
\((40-6-32)(A_1^2+A_2^2)\). For \(s=d\) we have \(A_2=0\) and
\(q\le24\), so the sum is again nonnegative. Now \(v\ge\theta\)
for every \(s\), and \(u\ge\theta\) for \(s\ge3\). This proves the
target bound for \(s=0\) and \(s\ge3\). If \(S=\{i\}\), the coordinate
\(a_i\) gives a translation and does not occur in the energy.
The bound holds on its orthogonal complement.

It remains to consider \(S=\{i,j\}\). The line \(a_i=-a_j\) with
\(a_C=0\) gives the rotation in the \(ij\)-plane. By \eqref{eq:block}
it is an eigenline of \(H_S\) with eigenvalue \(43-b\). On its
orthogonal complement, \(a_i=a_j=A_1/2\). Completing the square gives
\begin{align*}
 H_S(a)-\theta\|a\|^2
 =\tfrac12\big(A_1-2(b-2)A_2\big)^2+(v-\theta)\|a_C\|^2
 \quad+\big(42-2b-2(b-2)^2\big)A_2^2 .
\end{align*}
For \(d\ge6\) the last coefficient is \(34\). For \(d=5\) the last
two terms sum to \(6\|a_C\|^2-2A_2^2\ge0\), since \(|C|=3\).

The translation and rotation lines span \(\T_X\). The absence of mixed
terms with these eigenlines gives the first inequality in
\eqref{eq:joint} after restoring the factor two. The second follows
from \(\sum_x\|Bx\|^2=N\|B\|_{\F}^2\) and \(2(43-b)\ge74\).
\end{proof}

The adjustment \(b=6\) in dimension five can be seen in the block
\(S=\varnothing\). On the subspace \(\sum_i a_i=0\) the quotient
\(\Q(t)/\|t\|^2\) is \(2(40d-80)=240\) for \(d=5\), independently of
\(b\). Taking \(b=0\) would give \(251\) in Lemma~\ref{lem:low},
whereas \(b=6\) lowers this bound to \(239\).

We turn to the graph \(G\). A field on \(X\) prescribes only one
velocity per set \(V_x\). To control arbitrary velocities on \(G\),
we first estimate their distance from a rigid motion on each set.
The estimate allows distinct vertices at the same position to have
different velocities.

\begin{lemma}\label{lem:clique}
Let \(z_1,\ldots,z_l\in\R^d\) have mean \(\bar z\), diameter at most
\(H>0\) and scatter matrix
\(S_z=\sum_i(z_i-\bar z)(z_i-\bar z)^{\mathsf T}\).
For velocities \(w=(w_i)_{i=1}^l\) in \(\R^d\), the stiffness energy
of the complete graph at \(z=(z_i)_{i=1}^l\) is at least
\[
             \frac{\lambda_1(S_z)}{H^2}\,\dist(w,\T_z)^2 .
\]
\end{lemma}
\begin{proof}
Center the positions and subtract the orthogonal projection of \(w\)
onto \(\T_z\). Neither operation changes the energy. Write \(Z,U\)
for the matrices with centered position rows \(z_i^{\mathsf T}\)
and residual velocity rows \(u_i^{\mathsf T}\), respectively.
Both have zero column sums. Orthogonality to rotations means that
\(Z^{\mathsf T}U\) is orthogonal to every skew-symmetric matrix in the
Frobenius inner product, so it is symmetric.

Let \(K=ZU^{\mathsf T}\), let \(g\) be the column vector of its diagonal
entries and let \(\one\) be the all-ones vector. The matrix with entries
\(\ip{z_i-z_j}{u_i-u_j}\) is
\(g\one^{\mathsf T}+\one g^{\mathsf T}-K-K^{\mathsf T}\).
The first two terms are orthogonal to the last two, since \(K\)
has zero row and column sums. Taking half the squared Frobenius norm
gives
\begin{align*}
 \sum_{i<j}\ip{z_i-z_j}{u_i-u_j}^2
  =l\|g\|^2+(\one^{\mathsf T}g)^2
    +\tr(Z^{\mathsf T}Z\,U^{\mathsf T}U)
    +\tr\big((Z^{\mathsf T}U)^2\big)
  \ge\lambda_1(S_z)\|U\|_{\F}^2 .
\end{align*}
Here \(Z^{\mathsf T}Z=S_z\), and the last trace is nonnegative by
symmetry. Pairs at equal positions contribute zero on the left.
Dividing by \(H^2\) gives the claimed lower bound for the normalized
energy.
\end{proof}

We choose the matching endpoints so that they realize the matrices
\(M_{xy}\) and provide the scatter needed in Lemma~\ref{lem:clique}.
First write each \(M_{xy}\) as a sum of exactly \(w_{|T|}\) projections
\(uu^{\mathsf T}\) onto unit vectors \(u\), allowing repetitions.
For \(|T|=1\) and \(C=T^c\), the identity
\[
 N_T=(43-b(d-1))I_C+
 b\sum_{\substack{i<j\\i,j\in C}}(e_i-e_j)(e_i-e_j)^{\mathsf T}
\]
follows by comparing entries. The first term gives
\(43-b(d-1)\ge19\) copies of the projection onto each \(e_i\) with
\(i\in C\), and each difference gives \(2b\) copies of the projection onto
\((e_i-e_j)/2^{1/2}\). For \(|T|\in\{2,d\}\), take \(w_{|T|}\)
copies of the projection onto \(\one_T/|T|^{1/2}\). In all cases
apply \(D_x\) to the unit vectors to obtain the projections for \(M_{xy}\).
The number of projections is their total trace.

Set \(R=100d\). Orient each link \(\{x,y\}\) arbitrarily from \(x\)
to \(y\). For each projection \(uu^{\mathsf T}\) on this link,
each \(j\in[d]\) and each \(\varepsilon\in\{-1,1\}\), use one pair
of matching edges.
Assign the endpoints of both edges the respective positions
\begin{equation}\label{eq:positions}
   p_v=\varepsilon R e_j\quad(v\in V_x),\qquad
   p_z=\varepsilon R e_j+u\quad(z\in V_y).
\end{equation}
This uses \(4d=k\) edges per projection. Each matching edge has length
one, and each deleted edge within a set has coincident endpoints.
Place all remaining vertices of \(V_x\) at \(x\). Denote this placement
by \(p\). We will separate all coincident vertices at the end of the
proof.

\begin{lemma}\label{lem:cell}
For \(x\in X\), let \(\bar p_x\) be the mean position in \(V_x\) and
\(S_x=\sum_{v\in V_x}(p_v-\bar p_x)(p_v-\bar p_x)^{\mathsf T}\).
With \(H=2(R+1)\) and \(\sigma=1500\), we have
\begin{equation}\label{eq:scatter}
 \frac{S_x}{H^2}\succeq\sigma I,\qquad
 \frac1m\sum_{v\in V_x}(p_v-x)(p_v-x)^{\mathsf T}\preceq\frac1{20}I.
\end{equation}
In particular, the energy within \(V_x\) is at least \(\sigma\) times
the squared distance of the restricted field to the rigid motions of
that set.
\end{lemma}
\begin{proof}
The \(D\) matching endpoints in \(V_x\) fall into \(D/k\) groups of
size \(k\), one for each projection on an incident link. Within each
group, the positions are \(c\pm R e_j\) for \(j\in[d]\), each twice,
where \(c=0\) or \(c=u\). The mean is \(c\), and the scatter about
\(c\) is \(4R^2 I\). Replacing \(c\) by \(\bar p_x\) adds the positive
semidefinite matrix \(k(c-\bar p_x)(c-\bar p_x)^{\mathsf T}\).
Hence \(S_x\succeq(DR^2/d)I\). By \eqref{eq:degree},
\[
 \frac D{4d}=d\big((83-b)(d-1)+2\big)\ge1550,\qquad
 \frac{DR^2}{dH^2}\ge1550\left(\frac{500}{501}\right)^2>1500 .
\]
Every point has norm at most \(R+1\). As all pairs at unequal positions
in \(V_x\) are edges, Lemma~\ref{lem:clique} applies with diameter
bound \(H\).

The average of \((p_v-x)(p_v-x)^{\mathsf T}\) in one group is
\((R^2/d)I+(c-x)(c-x)^{\mathsf T}\), where
\(\|c-x\|^2\le(1+d^{1/2})^2<3d\).
The remaining \(m-D\) vertices contribute zero. Since \(m\ge R^4\),
\[
 \frac Dm\left(\frac{R^2}d+3d\right)
   <\frac{332\cdot10003}{10^8}<\frac1{20}.
\]
This proves the second estimate.
\end{proof}

The preceding lemma reduces the problem to fields that are rigid
on each \(V_x\). To compare the rotations on different sets, we use
the same origin for all of them. Write \(F(w)\) for the energy of a
field \(w\) on the matching edges at \(p\).

\begin{lemma}\label{lem:fit}
Let \(W_v=t_x+A_xp_v\) for \(v\in V_x\), where \(t_x\in\R^d\) and
\(A_x^{\mathsf T}=-A_x\). Write \(\bar A=N^{-1}\sum_x A_x\).
Then
\begin{align*}
 \frac{F(W)}k
 =\Q(t)+\frac{R^2}{d}\sum_{j=1}^d\Q\big((A_xe_j)_{x\in X}\big)
 \ge\Q(t)+\frac{74R^2}{d}\sum_x\|A_x-\bar A\|_{\F}^2 .
\end{align*}
\end{lemma}
\begin{proof}
Fix a projection \(uu^{\mathsf T}\) on the link from \(x\) to \(y\).
Let \(\alpha=u^{\mathsf T}(t_x-t_y)\) and
\(b_j=u^{\mathsf T}(A_x-A_y)e_j\). As \(u^{\mathsf T}A_yu=0\),
each edge in \eqref{eq:positions} contributes
\((\alpha+\varepsilon R b_j)^2\). The two copies at each sign give
\[
 \sum_{j=1}^d2\big((\alpha+Rb_j)^2+(\alpha-Rb_j)^2\big)
       =4d\alpha^2+4R^2\sum_{j=1}^d b_j^2 .
\]
Summing over the projections and the links gives the identity.
Apply \eqref{eq:joint} to the field \(x\mapsto A_xe_j\), whose mean is
\(\bar A e_j\), and sum over \(j\).
\end{proof}

We can now compare every velocity field with a single rigid motion.
The distinction between the \(D\) matching endpoints and the other
vertices will keep the error small even at \(m=R^4\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:low} proves (i), since \(4d/(d-1)\le5\).
For (ii), we first bound the Rayleigh quotient at \(p\) by fitting a
rigid motion on each set and then comparing the fitted field with a
global rigid motion. We finally estimate the change in the eigenvalue
under an explicit perturbation.

Take a field \(w\) at \(p\). Write \(E_0\) for its energy within the
sets, \(E_1=F(w)\) and \(E_*=E_0+E_1\). On each \(V_x\) project \(w\)
orthogonally onto the rigid motions to obtain \(W_v=t_x+A_xp_v\).
For \(z=w-W\), Lemma~\ref{lem:cell} gives \(\|z\|^2\le E_0/\sigma\).
Since the edges between sets form a matching, \(F(z)\le2\|z\|^2\).
The triangle inequality for the vector of strains, followed by
Cauchy--Schwarz, gives
\begin{equation}\label{eq:loss}
 F(W)^{1/2}\le E_1^{1/2}+(2E_0/\sigma)^{1/2}
                  \le\big((1+2/\sigma)E_*\big)^{1/2}.
\end{equation}

Write \(t_x=\bar t+Bx+h_x\) as in Lemma~\ref{lem:cube}. Let
\(C_x=A_x-\bar A\) and \(U^2=\sum_x\|C_x\|_{\F}^2\), with \(U\ge0\).
Combining Lemma~\ref{lem:fit} with \eqref{eq:joint} yields
\begin{equation}\label{eq:three}
 \frac{F(W)}k\ge
    \beta\|h\|^2+74N\|B\|_{\F}^2+\frac{74R^2}{d}U^2 .
\end{equation}
Choose the global rigid motion \(g_v=\bar t+(\bar A+B)p_v\).
On \(V_x\) the difference has the form
\[
 W_v-g_v=a_x+y_v,\qquad
 a_x=h_x+C_xx,\qquad y_v=(C_x-B)(p_v-x).
\]
The term \(y_v\) vanishes outside the matching endpoints. By
\eqref{eq:scatter} and \(\sum_x C_x=0\),
\[
 \frac{\|y\|^2}{m}\le\frac1{20}\sum_x\|C_x-B\|_{\F}^2
                    =\frac1{20}\big(U^2+N\|B\|_{\F}^2\big).
\]
Use \(\|a_x+y_v\|^2\le2\|a_x\|^2+2\|y_v\|^2\) only at the \(D\)
endpoints in each \(V_x\). The other \(m-D\) vertices contribute
exactly \((m-D)\|a_x\|^2\). Since \(D/m<10^{-6}\) by
\eqref{eq:degree}, we obtain
\begin{align*}
 \frac{\|W-g\|^2}{m}
 \le(1+D/m)\sum_x\|a_x\|^2+\frac{2\|y\|^2}{m}
 \le(1+10^{-6})\left(
       \big(\|h\|+(d+1)^{1/2}U\big)^2+\frac{N}{10}\|B\|_{\F}^2\right).
\end{align*}
Indeed, \(\sum_x\|a_x\|^2\le(\|h\|+d^{1/2}U)^2\), and replacing
\(d\) by \(d+1\) in this square increases it by at least \(U^2\).

Let \(\rho=1/\beta+d(d+1)/(74R^2)\). Weighted Cauchy--Schwarz gives
\[
 \big(\|h\|+(d+1)^{1/2}U\big)^2
 \le \rho\left(\beta\|h\|^2+\frac{74R^2}{d}U^2\right).
\]
Since \(74\rho\ge74/252>1/10\), \eqref{eq:three} bounds
\(\|W-g\|^2/m\) by \((1+10^{-6})\rho F(W)/k\).
The residual \(z\) is orthogonal to \(W-g\) on each set. Therefore
\eqref{eq:loss} gives
\begin{align*}
 \frac{\beta}{m}\dist(w,\T_p)^2
 \le \frac{\beta}{m}\big(\|z\|^2+\|W-g\|^2\big)
 \le\left(\frac{\beta k}{m\sigma}
    +(1+10^{-6})\beta\rho(1+2/\sigma)\right)\frac{E_*}{k}
 \le\frac{501}{500}\frac{E_*}{k}.
\end{align*}
For the last inequality, \(R=100d\), \(m\ge R^4\) and \(d\ge5\)
give \(\beta k/(m\sigma)<10^{-6}\) and
\(\beta\rho\le1+252\cdot6/(74\cdot5\cdot10^4)<1+1/2000\).
Thus the coefficient is at most
\(10^{-6}+(1+10^{-6})(1+1/2000)(1+1/750)<501/500\).
By \eqref{eq:scatter} each set affinely spans \(\R^d\).
Taking \(w\perp\T_p\) in \eqref{eq:rayleigh} now yields
\begin{equation}\label{eq:base}
 \frac m k\lambda_{r_d+1}(L_d(G,p))\ge\frac{500\beta}{501}.
\end{equation}

It remains to separate the vertices. Distinct positions of \(p\) are
at least \(1/R\) apart. Indeed, distinct cube vertices are at least
\(2\) apart, and a matching endpoint is at distance at least
\(R-1-d^{1/2}\) from the cube. Two different base points
\(\varepsilon R e_j\) in \eqref{eq:positions} are at distance at least
\(2^{1/2}R\), and the offsets have norm at most one. At the same base point,
each nonzero offset has support of size \(s\in\{1,2,d\}\), with all
nonzero entries of absolute value \(s^{-1/2}\). Different offsets thus
differ by at least \(d^{-1/2}\) in some coordinate.

Choose any bijection \(\iota\colon V\to\{1,\ldots,n\}\), where \(n=Nm\),
and set
\begin{equation}\label{eq:injective}
 \eta=\frac1{4096Rm^2},\qquad
             p_v^*=p_v+\eta\,\frac{\iota(v)}n e_1 .
\end{equation}
This separates coincident vertices and changes every difference vector
by less than \(\eta<1/R\), so \(p^*\) is injective.
For an edge of positive length at \(p\), write \(a,a'\) for its old
and new difference vectors and \(u,u'\) for their unit directions.
The triangle inequality gives
\[
 \|u'-u\|\le\frac{2\|a'-a\|}{\|a\|}<2R\eta,\qquad
 \|u'u'^{\mathsf T}-uu^{\mathsf T}\|_{\op}
               \le2\|u'-u\|<4R\eta.
\]
Summing \(\|w_v-w_z\|^2\le2(\|w_v\|^2+\|w_z\|^2)\) over these
edges gives at most \(2(m-1)\|w\|^2\), since \(G\) is
\((m-1)\)-regular. Edges of zero length at \(p\) add a positive
semidefinite matrix at \(p^*\). Hence
\[
 L_d(G,p^*)\succeq L_d(G,p)-8R\eta(m-1)I .
\]
By \eqref{eq:injective}, the loss is less than \(1/(512m)\).
Applying the min--max principle at index \(r_d+1\) and using
\eqref{eq:base} proves (ii), since
\(\beta/501+1/(512k)<3/4\).
\end{proof}

\section{Fixed degree and stability under edge changes}\label{sec:larger}

Fix the graph \(G\) constructed in Section~\ref{sec:proof}, with its
placement \(p\) before the perturbation \eqref{eq:injective}. Thus
\(d\) and \(m\) are fixed throughout this section. We increase the
order by replacing each vertex \(v\) with an independent set \(U_v\)
of size \(\ell\ge2\). For each edge \(\{v,z\}\), join \(U_v\) to \(U_z\)
by a copy of the same connected \(r\)-regular bipartite graph \(B\)
with \(\ell\) vertices in each part. Denote the resulting graph by
\(H_B\). It is simple, connected and \(r(m-1)\)-regular.

When \(B\) is complete bipartite, this is the usual balanced blow-up
of \(G\). For the placement that assigns \(p_v\) to each vertex in \(U_v\),
Jung and Lew give the full stiffness spectrum of the blow-up
(see Corollary~1.2 of~\cite{JL}).
For a general regular \(B\), a lower bound on its Laplacian gap
suffices to control the velocities of mean zero on each \(U_v\).

\begin{lemma}\label{lem:lift}
Let \(\gamma=\lambda_2(L(B))\). Then
\[
 a_{d-1}(H_B)\le\frac{rk}{m}(\beta-1),\qquad
 a_d(H_B)\ge\min\left\{\frac{rk}{m}\frac{500\beta}{501},
                              \gamma\sigma\right\},
 \qquad \sigma=1500 .
\]
\end{lemma}
\begin{proof}
Apply the proof of Lemma~\ref{lem:low} to the sets
\(\bigcup_{v\in V_x}U_v\) of size \(m\ell\). Each link now has
\(r\ell\) times as many edges. The upper bound thus increases by
a factor of \(r\).

For the lower bound assign position \(p_v\) to all vertices of \(U_v\).
Decompose a velocity field orthogonal to the rigid motions into the
field of its means on the sets \(U_v\) and a field \(z\) of sum zero
on each \(U_v\). The two fields are orthogonal. Their mixed energy
on every copy of \(B\) vanishes, since each vertex on either side
has degree \(r\) and all edges in the copy have the same direction
or all have length zero. Rigid motions are constant on each \(U_v\),
so the means, viewed as a field on \(G\), are orthogonal to \(\T_p\).
For this field the energy is multiplied by \(r\ell\) and the squared
norm by \(\ell\). Hence \eqref{eq:base} gives the first term in the
minimum.

For each edge \(\{v,t\}\) of positive length at \(p\), let
\(u_{vt}=(p_v-p_t)/\|p_v-p_t\|\). Project the residual velocities on
\(U_v\cup U_t\) onto \(u_{vt}\). The resulting scalar function has
mean zero, so its energy on the copy of \(B\) is at least \(\gamma\)
times its squared norm. To sum these bounds, fix \(v\in V_x\).
Every vertex in \(V_x\) at a position different from \(p_v\) is
adjacent to \(v\). By \eqref{eq:scatter},
\begin{align*}
 \sum_{\substack{\{v,t\}\in E\\p_t\ne p_v}}u_{vt}u_{vt}^{\mathsf T}
 \succeq \frac1{H^2}\sum_{t\in V_x}
                         (p_v-p_t)(p_v-p_t)^{\mathsf T}
 =\frac1{H^2}\big(S_x+m(p_v-\bar p_x)(p_v-\bar p_x)^{\mathsf T}\big)
 \succeq \sigma I .
\end{align*}
Thus the energy of \(z\) is at least \(\gamma\sigma\|z\|^2\).
The lifted placement affinely spans \(\R^d\), so \eqref{eq:rayleigh}
gives the claimed lower bound.
\end{proof}

Following~\cite{LNPR}, we call a sequence of graphs of increasing
order a family of \emph{\(d\)-rigidity expanders} if \(a_d\) is bounded
away from zero along the sequence. We can keep the degree fixed and
the difference \(a_d-a_{d-1}\) bounded away from zero as well.

\begin{corollary}\label{cor:expander}
For all integers \(d\ge5\) and \(m\ge(100d)^4\) there are connected
\(3(m-1)\)-regular simple graphs \(H'\) of arbitrarily large order
satisfying
\[
                 a_d(H')-a_{d-1}(H')>\frac{3k}{4m}.
\]
In particular, they form a family of \(d\)-rigidity expanders.
\end{corollary}
\begin{proof}
Take \(B\) as in \eqref{eq:mss}. Then \(r=3\) and
\(\gamma\sigma\ge(3-2\cdot2^{1/2})\sigma>3k\beta/m\).
Apply Lemma~\ref{lem:lift} and use \(500\beta/501>\beta-3/4\).
\end{proof}

For the complete bipartite graph \(K_{\ell,\ell}\), the degree and
the Laplacian gap are both \(\ell\). This gives a linear difference
and an explicit bound on the effect of modifying edges.

\begin{corollary}\label{cor:dense}
For an integer \(\ell\ge2\), let \(H_\ell=H_{K_{\ell,\ell}}\) and
\(n_\ell=2^dm\ell\). Let \(P\) and \(J\) be graphs on the vertex set
of \(H_\ell\) whose edges are respectively deleted from and added to
\(H_\ell\), and denote the resulting simple graph by \(H'\). Then
\[
 a_d(H')-a_{d-1}(H')>
 \frac{k}{2^{d+2}m^2}\,n_\ell-2\big(\Delta(P)+\Delta(J)\big),
\]
where \(\Delta\) denotes maximum degree.
\end{corollary}
\begin{proof}
As \(\sigma>k\beta/m\), Lemma~\ref{lem:lift} gives
\[
 a_d(H_\ell)-a_{d-1}(H_\ell)>
             \frac{\ell k}{4m}=\frac{k}{2^{d+2}m^2}\,n_\ell .
\]
In any dimension and at any placement, the stiffness energy of a
graph \(Y\) on the same vertices is at most
\[
       \sum_{\{v,t\}\in E(Y)}\|w_v-w_t\|^2
                         \le 2\Delta(Y)\|w\|^2 ,
\]
where \(E(Y)\) is its edge set. The min--max principle therefore
bounds the loss in dimension \(d\) by \(2\Delta(P)\) and the gain
in dimension \(d-1\) by \(2\Delta(J)\). Taking the respective
suprema over placements preserves these bounds.
\end{proof}

\section{Concluding remarks}\label{sec:end}

Why does the construction start in dimension five? The coordinate
functions in Lemma~\ref{lem:low}, extended constantly over each
\(V_x\), span a \(d\)-dimensional space of centered functions. Every
nonzero function in this space has Laplacian quotient
\(\mu=2k(w_1+(d-1)w_2+w_d)/m\). The lemma gives the upper bound
\(\mu/(d-1)\) in dimension \(d-1\). The same space also gives an
upper bound in dimension \(d\).

\begin{proposition}\label{prop:scalar}
Let \(G\) be a graph on \(n\) vertices and \(2\le d<n\).
Suppose a \(d\)-dimensional space of centered functions satisfies
\(f^{\mathsf T}L(G)f\le\mu\|f\|^2\) for every function \(f\) in
the space. Then
\[
                       a_d(G)\le\frac{2\mu}{d+2}.
\]
\end{proposition}
\begin{proof}
Fix an affinely spanning injective placement \(p\) and let \(P\) be
the matrix with rows \(p_v^{\mathsf T}\). Let the columns of \(U\)
form a basis of the given space. A velocity matrix \(W\) with zero
column sums is orthogonal to \(\T_p\) if \(P^{\mathsf T}W\) is symmetric.

If \(P^{\mathsf T}U\) is singular, there is a nonzero function \(f\)
in the space with \(P^{\mathsf T}f=0\). The \(d\) fields \(fe_i^{\mathsf T}\)
are orthogonal to \(\T_p\). Their energies sum to
\(f^{\mathsf T}L(G)f\), so the least quotient is at most
\(\mu/d\le2\mu/(d+2)\).

Otherwise let \(W=U(P^{\mathsf T}U)^{-1}\), so \(P^{\mathsf T}W=I\).
Let \(\mathcal A\) be an orthonormal basis of the trace-zero symmetric
\(d\times d\) matrices in the Frobenius inner product.

For each \(A\in\mathcal A\), the field \(WA\) has zero column sums and
satisfies \(P^{\mathsf T}WA=A\ne0\). Thus \(WA\) is nonzero and
orthogonal to \(\T_p\).

For \(z\in\R^d\) and a unit vector \(u\in\R^d\), the orthogonal
projection of \(zu^{\mathsf T}\) onto this matrix space is
\((zu^{\mathsf T}+uz^{\mathsf T})/2-(z^{\mathsf T}u)I/d\).
Its squared norm gives
\begin{equation}\label{eq:projection}
 \sum_{A\in\mathcal A}(z^{\mathsf T}Au)^2
    =\tfrac12\|z\|^2+\big(\tfrac12-1/d\big)(z^{\mathsf T}u)^2
    \le(1-1/d)\|z\|^2 .
\end{equation}
Take \(z^{\mathsf T}\) to be a row of \(W\) and sum the equality in
\eqref{eq:projection} over \(u=e_1,\ldots,e_d\) and over all rows.
This yields
\[
       \sum_{A\in\mathcal A}\|WA\|_{\F}^2
         =\frac{(d-1)(d+2)}{2d}\|W\|_{\F}^2 .
\]
Next take \(z^{\mathsf T}\) to be the difference of the two rows of
\(W\) on an edge, and let \(u\) be its unit edge direction.
Summing the inequality in \eqref{eq:projection} over edges and applying
the hypothesis to each column of \(W\) gives
\[
       \sum_{A\in\mathcal A}\mathcal E_p(WA)
                \le(1-1/d)\mu\|W\|_{\F}^2 .
\]
At least one field has quotient at most the ratio of these two sums,
which is at most \(2\mu/(d+2)\). The result follows from
\eqref{eq:rayleigh} by taking the supremum over \(p\).
\end{proof}

For \(2\le d\le4\), we have \(2/(d+2)\le1/(d-1)\).
When \(d=4\), the same four-dimensional space of centered functions
gives the upper bound \(\mu/3\) for both \(a_4(G)\) and \(a_3(G)\).
A counterexample with \(a_4(G)>a_3(G)\) would therefore require
\(a_3(G)<\mu/3\). Proposition~\ref{prop:scalar} leaves both
\(a_3(G)\le a_2(G)\) and \(a_4(G)\le a_3(G)\) undecided.

\section*{Acknowledgments}
Yongchun Lu was partially supported by the Young Science and Technology Talent Cultivation Program for Doctoral Students of the China Association for Science and Technology (CAST).
Research of Ao Fan was supported by the Zhengzhou University Young Student Basic Research Projects (grant number ZDBJ202521).

\section*{Use of generative AI}

Generative AI tools were used to assist in discussing proof strategies, checking proofs. The authors take responsibility for all content of the manuscript.

\end{document}